\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={The complex cut body on four labels},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[lemma]{Example}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}

\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[The complex cut body on four labels]{The complex cut body on four labels}
\author{Jon McBee}
\thanks{Independent Researcher, Coracle. ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 13, 2026}
\newcommand{\T}{\mathbb T}
\newcommand{\K}{\mathcal K}
\newcommand{\Ell}{\mathcal E}
\newcommand{\F}{\mathcal F}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\co}{\operatorname{conv}}
\newcommand{\oo}{\mathcal O}
\newcommand{\HHh}{\mathcal A}

\begin{document}

\begin{abstract}
We prove the four-label second lifting conjecture of Sinjorgo,
Sotirov and Anjos. The lifted spectrahedron has rank-four extreme
points whose ranges contain no phase vector of the prescribed form.
A sparse optimal dual slack nevertheless permits deletion of one
coordinate, after which a phase contact can be constructed and the
coordinate restored. This gives a six-monomial Hermitian sum of squares
at the exact minimum. Eliminating the lift gives one scalar inequality
in the principal three-minors and the oriented triangle products.
Every proper exposed face meeting the positive definite cone is a
tetrahedron. Every point of the body is a mixture of at most four
phase projectors, including singular points. The last assertion uses
the connectedness of a space of pairs of phases orthogonal in an
inverse correlation metric. Individual fibres can be disconnected.
\end{abstract}
\maketitle

\section{The four-label problem}

Write $\T=\{z\in\CC:|z|=1\}$, $[x]=xx^*$ and
\[
 \Ell_n=\{C=C^*\succeq0:C_{ii}=1\},\qquad
 \K_n=\co\{[x]:x\in\T^n\}.
\]
We drop the subscript when $n=4$. A point of $\K_n$ is called
\emph{toroidal}. Its toroidal rank is the least number of atoms in a
convex representation. Compactness follows from compactness of the
torus and finite dimension. Interiors and boundaries below are
relative to the real affine space of Hermitian matrices with diagonal
one. This is the affine hull of $\K_n$, since the nonconstant
characters $x_i\overline{x_j}$, $i\ne j$, are distinct. The identity
is interior, as any supporting affine form vanishing there has zero
mean on the torus and hence vanishes identically.

The first semidefinite relaxation replaces $\K_n$ by $\Ell_n$.
They agree for $n\le3$ and differ at four \cite{LT,JLLL,SSA}.
Jarre, Lieder, Liu and Lu studied the next lifting \cite{JLLL}.
Sinjorgo, Sotirov and Anjos \cite[Sec.~6]{SSA} proved the equivalence
of several projected liftings. Their smallest uses
\begin{equation}\label{eq:basis}
 m=(1,x,y,z,y/x,z/x)^t,\qquad x,y,z\in\T.
\end{equation}
Allow any PSD matrix with unit diagonal and the equalities between
entries in $[m]$ that result from identical Laurent monomials.
Denote its principal projection onto the first four positions by
$L(\mathcal B_1)$. No representing measure is required in this
definition.

\begin{theorem}[The second lifting]\label{thm:lift}
$L(\mathcal B_1)=\K$. For every real affine form $f$ on Hermitian
matrices, with minimum $\mu$ on $\K$, there is a PSD matrix $Z$ such
that on $\T^3$
\[
 f([(1,x,y,z)^t])-\mu=m^*Zm.
\]
In particular the right side is a sum of squared moduli of linear
combinations of the six monomials in \eqref{eq:basis}.
\end{theorem}

This resolves \cite[Conjecture~1]{SSA} and
\cite[Conjecture~3.36]{Thesis}. The proof uses a dual contact and
applies to projections of any rank. It gives strict distinctions
between exactness after projection, representability of an individual
lift, and preservation of rank in an extension.

For a Hermitian matrix $C$ set
\[
 d_i(C)=\det C_{-i,-i},\qquad
 T_{ijk}(C)=\Im(C_{ij}C_{jk}C_{ki}),\qquad
 \oo(C)=T_{234}-T_{134}+T_{124}-T_{123}.
\]
Suppressing $C$ in the entries on the right will be convenient.
The sign of $\oo$ depends on the order of the labels.

\begin{theorem}[Membership and faces]\label{thm:area}
For $C\in\Ell$,
\begin{equation}\label{eq:area}
 C\in\K\quad\Longleftrightarrow\quad
 4\oo^2\le 2\sum_{i<j} d_i d_j-\sum_i d_i^2+
                    8\sqrt{d_1d_2d_3d_4}.
\end{equation}
The formula includes all zero minors. At a positive definite point
of $\K$, equality is equivalent to being on the boundary. Each proper
exposed face containing a positive definite point is a tetrahedron,
and every such point on the boundary has a unique representing
probability measure on phase projectors.
\end{theorem}

The right side of \eqref{eq:area} is the polynomial-with-radical
expression for sixteen times the squared area of a cyclic
quadrilateral with side lengths $\sqrt{d_i}$ whenever such a
quadrilateral exists. No existence assumption is needed to use
the test. For Gaussian rational entries, testing the sign before
squaring the radical comparison suffices for exact arithmetic.

\begin{theorem}[Four atoms]\label{thm:four}
Every $C\in\K$ has toroidal rank at most four. All positive definite
members have toroidal rank four. Four can also be needed in rank three.
\end{theorem}

For the Schur multiplier $X\mapsto C\circ X$, membership in $\K$
is equivalent to being mixed unitary and the two minimal lengths agree
\cite[Proposition~12]{GL}. Indeed, the map fixes each coordinate
projector, so every unitary with positive weight in such a mixture
must be diagonal. Thus Theorems~\ref{thm:area} and \ref{thm:four}
give a scalar decision procedure and the sharp worst-case number of
unitaries for these channels on four levels. The rank-three lower
bound already occurs in \cite[Example~16]{GL}. We give a rational
variant that forces a rank increase in every moment extension
containing the translated six labels.

\subsection*{Proof structure}
Section~\ref{sec:projection} establishes Theorem~\ref{thm:lift}.
Section~\ref{sec:disks} derives the scalar inequality and the rank of
the boundary completion. Section~\ref{sec:faces} uses that rank to
identify the contact set. Sections~\ref{sec:subtract}--\ref{sec:length}
prove Theorem~\ref{thm:four}, needing the rank estimate but independent
of the face classification. Section~\ref{sec:examples} supplies the
rank counterexamples.

\section{Phase contact by deletion}\label{sec:projection}

\subsection{The paired model}
Put $q=3$ and order the six labels as
$(x,y,z,1,y/x,z/x)$. In this order the feasible matrices are
\begin{equation}\label{eq:paired}
 \F_q=\left\{
 \begin{pmatrix}A&B\\B^*&A\end{pmatrix}\succeq0:
 A_{ii}=1,\quad B_{ii}=B_{11}\right\}.
\end{equation}
Indeed the exponents in the two halves are $e_i$ and $e_i-e_1$.
Difference vectors have coordinate sum zero within a half, and
$1$ or $-1$ across the halves. Among the upper-to-lower differences
$e_1+e_i-e_j$ only the diagonal ones repeat. These are all the
conditions. The projection $\pi$ keeps the upper half and the first
lower position, a fixed permutation of the original four labels.

Write $w=(u,su)$ with $u\in\T^q$ and $s\in\T$. We call $w$ paired.
At $q=3$ division by $su_1$ recovers the reordered list. Every
phase four-vector occurs in the projection by taking $s$ to be its
last coordinate divided by its first. Hence $\K\subseteq\pi\F_3$.

\begin{lemma}[Short paired lists]\label{lem:short}
For $q\le3$ every member of $\F_q$ of rank at most three is a convex
combination of paired projectors. For $q=2$ this holds in all ranks.
\end{lemma}
\begin{proof}
First, any rank-$r$ member of $\Ell_q$ has a Gram factorization
$UU^*$ with $U$ of full column rank $r$. A supported Hermitian
perturbation $UXU^*$ has $r^2$ real parameters. If $r^2>q$ there is
a nonzero one preserving the diagonal. Both signs are feasible for
sufficiently small magnitude, so extreme points satisfy $r^2\le q$.
For $q\le3$ compact convexity gives $\Ell_q=\K_q$.

For the paired matrix take a full-column Gram factor with halves
$U,V$. The equality $UU^*=VV^*$ gives an isometry between the spans
of the two row lists, extending to a unitary on the whole Gram space.
Thus $V=UW$. The spectral projections $E_s$ of $W$ give
\[
 T=\sum_s [(1,s)^t]\otimes A_s,\qquad A_s=UE_sU^*\succeq0.
\]
For every $i$, both $\sum_s(A_s)_{ii}$ and
$\sum_s s(A_s)_{ii}$ are independent of $i$. At most three distinct
points of the circle are affinely independent over $\RR$. Thus, when
the rank is at most three, each $A_s$ has constant diagonal. A zero
diagonal means a zero matrix, and each nonzero $A_s$ becomes an
ordinary $q$-label correlation upon normalization. Apply the preceding
paragraph.

For $q=2$ and rank four, subtract the largest possible multiple of
any paired projector that leaves a PSD remainder. Its rank drops
and its diagonal is constant. Normalization and the first part give
the assertion. Every atom with positive coefficient in a PSD
decomposition belongs to the range.
\end{proof}

\begin{lemma}[One extra coordinate]\label{lem:contact}
Let $D$ be a five-by-five correlation of rank at least three whose
leading block $G$ belongs to $\F_2$. Then $\ran D$ contains
$(a,b,sa,sb,\eta)^t$ with $a,b,s,\eta\in\T$.
\end{lemma}
\begin{proof}
Projection of $\ran D$ onto the first four coordinates gives $\ran G$,
as seen by taking a Gram factor. If the last axis lies in $\ran D$,
use Lemma~\ref{lem:short} and adjust the last coordinate freely.
Otherwise the range is the graph of a functional $L$ on $\ran G$.
In this case $\rank G\ge3$, and, extending $L$ linearly,
\[
 D=\binom I L G\binom I L^{\!*}.
\]
For a paired decomposition $G=\sum_j p_j[w_j]$ the last diagonal
gives $\sum_j p_j |Lw_j|^2=1$.

It suffices that the paired vectors of $\ran G$ be connected. In
rank four this is immediate. In rank three $G$ commutes with the
conjugate reversal
\[
 J(t_1,t_2,t_3,t_4)=(\bar t_4,\bar t_3,\bar t_2,\bar t_1),
\]
by \eqref{eq:paired}. Its one-dimensional kernel has a $J$-fixed
unit generator, obtained by changing phase. Writing
$w=a(1,x,s,sx)^t$, its range equation is therefore
\[
 A+Bx+s(\bar B+\bar A x)=0 .
\]
On the unit circle the second coefficient is
$x\overline{A+Bx}$. For $|A|\ne|B|$ we have a continuous graph over
$x$. For $|A|=|B|$ both are nonzero and the left side factors as
$\bar A(x+A/B)(s+B/\bar A)$. Two intersecting circles are connected.
The free phase $a$ preserves connectedness. Thus the range of
$|Lw|^2$ on these vectors is an interval containing the average one.
\end{proof}

The rank hypothesis is necessary. Let $f=(1,1,1,1)$ and
$g=(1,-1,-1,1)$. The matrix
$[(f,2)^t]/4+3[(g,0)^t]/4$ has rank two and the required block.
Its range vectors are $(a,b,b,a,a+b)^t$. Paired unit entries force
$a^2=b^2$, so the last modulus is zero or two.

\begin{proof}[Proof of Theorem~\ref{thm:lift}]
Minimize a real linear objective of the projection over $\F_3$.
Constants can be restored at the end. Take an optimizer $T$, which
exists by compactness. There is an optimal PSD slack $Z$ with
$ZT=0$ and
\begin{equation}\label{eq:slack}
 f(\pi X)-\mu=\tr(ZX)\quad(X\in\F_3),\qquad
 Z_{\rm upper,lower}=
 \begin{pmatrix} *&0&0\\ *&*&0\\ *&0&*\end{pmatrix},
\end{equation}
where for now $\mu$ is the lifted minimum.

For completeness, write the independent real affine equations as
$\HHh X=b$, using the six diagonal equations first, and the lifted
objective as $\tr(FX)$. The cone
\[
 \{(\HHh X,\tr(FX)+t):X\succeq0,\ t\ge0\}
\]
is closed since along a converging sequence its first six coordinates
bound the trace, hence $X$ and then $t$. A nonzero supporting normal
$(y,\lambda)$ at $(b,\mu)$ can be chosen nonnegative on the cone.
It annihilates $(b,\mu)$ and $\lambda\ge0$. Since $b=\HHh I$ is
interior to the first projection by surjectivity, $\lambda=0$ is
impossible. Scale to $\lambda=1$. Then $Z=F+\HHh^*y\succeq0$ gives
the equality in \eqref{eq:slack}. At $T$ the trace is zero, which
for PSD matrices implies $ZT=0$. Only the first lower coordinate
is observed, and the cross-block constraints involve only diagonal
positions. This gives the displayed zeros.

If $Z=0$, any paired point is optimal. If $\rank T\le3$,
Lemma~\ref{lem:short} gives an optimal paired point. Suppose then
that $\rank T\ge4$ and $Z\ne0$. If the common diagonal block $A$
is singular, $\ker A\oplus\ker A\subseteq\ker T$ by positivity.
Ranks force $\rank A=2$ and
$\ran T=\ran A\oplus\ran A$. An ordinary phase decomposition of $A$
supplies a unit phase vector in its range, and we can take the same
vector twice.

Assume now $A\succ0$. Factor $Z=RR^*$ with $r\le2$ independent
columns and write $R=(P^t,Q^t)^t$ in halves. Each of $P,Q$ is
injective because $\ran R\subseteq\ker T$ and no nonzero vector
of that kernel is supported on just one half. The cross-block
$PQ^*$ is singular. By triangularity one diagonal entry vanishes.
If it is the first, the entire first row vanishes and $Q^*$ is
onto, so row one of $P$ vanishes. If it is the second or third,
that whole column vanishes and injectivity of $P$ forces the
corresponding row of $Q$ to vanish. In all cases $Z$ has a zero
row and column.

Delete this coordinate in $T$ and $Z$. The remaining principal
matrices $D,S$ obey $SD=0$. Deleting a Gram row loses at most one
rank, so $\rank D\ge3$. Two complete pairs and a singleton remain.
By Lemma~\ref{lem:contact} we obtain a phase vector in $\ran D$
with a common ratio $s$ on the two pairs. Restore the missing
partner using that ratio. The resulting paired vector $w$ obeys
$Zw=0$. Its projector attains the minimum by \eqref{eq:slack}.
The construction requires no lift of the contact into $\ran T$.

Thus every objective on the projection attains its minimum on a
phase projector. Separation of compact convex sets proves equality
with $\K$. Evaluating \eqref{eq:slack} on paired projectors,
undoing the permutation and factoring the PSD slack proves the
sum of squares assertion.
\end{proof}

\section{Eliminating the lift}\label{sec:disks}

\begin{lemma}[Five rows]\label{lem:five}
Order five squarefree products as $12,34,13,24,14$, where $ij$
represents $x_i x_j$. Put $D_{ee}=1$ and prescribe
$D_{ij,ik}=C_{jk}$ for distinct indices, using unordered edge labels.
The two disjoint edge pairs are free. For $C\in\Ell$, membership in
$\K$ is equivalent to a PSD completion of $D$.
\end{lemma}
\begin{proof}
For a phase representation take the same mixture of
$[v(x)]$ with $v(x)_{ij}=x_i x_j$. Conversely glue $C$ on
$(11,12,13,14)$ to a completion on the five stated labels.
The shared block on $(12,13,14)$ is $C_{\{2,3,4\}}$.
Identify the two spans of the shared Gram vectors isometrically
and place the two orthogonal complements in mutually orthogonal
summands. This also works for singular overlaps. In the order
$(11,12,13,14,24,34)$ the diagonal blocks are equal and every
cross-diagonal entry is $C_{14}$. The two entries from $11$ to
$24,34$ are free. Apply Theorem~\ref{thm:lift} with the projection
onto the first four coordinates.
\end{proof}

\subsection{Two circular disks}
Write $(a,b,c,d,e,f)$ for
$(C_{12},C_{13},C_{14},C_{23},C_{24},C_{34})$. After taking the
Schur complement at $14$ the remaining partial matrix is
\[
 \begin{pmatrix}
 A&*&g&k\\ *&E&\bar h&\bar l\\
 \bar g&h&B&*\\ \bar k&l&*&D_0
 \end{pmatrix},\quad
 \begin{aligned}
 A&=1-|e|^2,& E&=1-|b|^2,\\
 B&=1-|f|^2,& D_0&=1-|a|^2,\\
 g&=d-e\bar f,& h&=c-fb,\\
 k&=c-ea,& l&=d-\bar a b .
 \end{aligned}
\]
In particular
\[
 (d_1,d_2,d_3,d_4)=(AB-|g|^2,BE-|h|^2,AD_0-|k|^2,D_0E-|l|^2).
\]
Suppose $BD_0>0$. The unknown in position $(1,2)$ of this
four-by-four matrix must lie in two closed disks
\begin{equation}\label{eq:disks}
 |z-gh/B|\le\sqrt{d_1d_2}/B,\qquad
 |z-kl/D_0|\le\sqrt{d_3d_4}/D_0 .
\end{equation}
Indeed these are the PSD conditions after taking Schur complements
at the third and fourth coordinates in the two triples. Diagonal
nonnegativity follows from the four minors. The conditions suffice
by gluing the two triples on their first two vectors.

\begin{proof}[Proof of the membership assertion of Theorem~\ref{thm:area}]
Set
\begin{align*}
 P&=(d_1+d_2-d_3-d_4)/2+i\oo\\
  &=df\bar e-\bar a c\bar e+\bar b\bar f c-da\bar b-|f|^2+|a|^2 .
\end{align*}
The cancellation that removes the two denominators is
\begin{align}
 &|D_0 gh-Bkl|^2-D_0^2 d_1 d_2-B^2 d_3 d_4 \notag\\
 &\hspace{35mm}=BD_0(|P|^2-d_1d_2-d_3d_4).\label{eq:cancel}
\end{align}
For one direct check, substitute the four formulas for the minors,
cancel $B D_0$ and collect the mixed terms. The remaining identity is
\[
 |P|^2=|gh-kl|^2+(B-D_0)
 \bigl(AE(B-D_0)-A(|h|^2-|l|^2)-E(|g|^2-|k|^2)\bigr).
\]
Expansion using the entries above proves it with no PSD hypothesis.
Thus the comparison of the center distance with the sum of radii
in \eqref{eq:disks} becomes
\begin{equation}\label{eq:link}
 |P|\le\sqrt{d_1d_2}+\sqrt{d_3d_4}.
\end{equation}
Squaring gives \eqref{eq:area}. If $BD_0=0$ a pair of unit Gram
vectors is proportional. Delete one, represent the remaining
three-label correlation by phases, and restore the deleted vector
by its fixed phase. This proves membership in every such case.
Approximation within $\K$ by mixing with the identity gives
\eqref{eq:area} there too.
\end{proof}

\begin{lemma}[Boundary completion]\label{lem:boundary}
Let $C\succ0$ belong to $\K$. It is on the boundary exactly when
\eqref{eq:area} is tight. In that event the completion in
Lemma~\ref{lem:five} is unique and has rank three.
\end{lemma}
\begin{proof}
Strict inequality persists in a neighborhood, so it gives interior.
All four radii factors $d_i$ and both denominators in
\eqref{eq:disks} are positive. Equality means external tangency.
It precludes a positive definite completion, as both triple
inequalities would then be strict. An interior point could be
written as a proper mixture of $I$ and another point of $\K$,
yielding such a completion by mixing with $I_5$.

At tangency the common value $z$ satisfies $|z|<\sqrt{AE}$. Each
disk lies inside $|z|\le\sqrt{AE}$ by its defining triple. If
$z$ were on that outer circle, both positive-radius disks would have
the same outward normal there, contrary to external tangency. Thus
the leading pair is independent. Both triples are singular, which
uniquely determines the last two vectors in the span of that pair.
The cycle has rank two and the reinstated pivot gives rank three.
\end{proof}

\section{Positive definite exposed contacts}\label{sec:faces}

\begin{proof}[Proof of the face assertion of Theorem~\ref{thm:area}]
Let a proper supporting hyperplane meet $\K$ in a face containing
$C\succ0$. Call a phase projector on this hyperplane a contact.
A finite representation of $C$ uses only contacts, among which
we can choose four independent phase vectors. Adjoin any other
finite list of contacts by mixing $C$ with their average, keeping
a positive weight on $C$. This stays on the same hyperplane and is
positive definite.

For this enlarged list form the six rows of all squarefree products
$x_i x_j$ across the columns. Any five rows have rank at most three
by Lemma~\ref{lem:boundary}, applied after a permutation. Positive
weights do not change the row rank. The full array therefore has rank
at most three, since any four independent rows would occur in a
five-row subarray.

For each column choose $\tau^2=x_1x_2x_3x_4$ and put
\[
 z=(x_1x_2,x_1x_3,x_1x_4)/\tau .
\]
Dividing the six entries by $\tau$ pairs $z_i$ with $\bar z_i$.
Taking real and imaginary parts in each pair is an invertible
complex row transformation and yields a real array. Thus the real
span $V\subseteq(\RR^2)^3$ of all contact triples has dimension at
most three. The sign choice of $\tau$ disappears in projective space.
We can reconstruct the observed phase projector from
\begin{equation}\label{eq:real}
 (z_1z_2z_3,z_1,z_2,z_3)^t=(x_1/\tau)x.
\end{equation}
In particular distinct contacts give distinct projective points.

Let $Q_i$ be squared norm on the $i$th planar block restricted to
$V$. Their sum is positive definite, and $Q_1=Q_2=Q_3$ on contact
lines. No three of the four selected projective points can be
collinear. Indeed the differences would vanish identically on their
two-dimensional span, since a binary quadratic with three projective
roots is zero. There the common form is positive definite. Taking
the first block as an isometric coordinate $z$ for that form, the
three blocks on the unit circle become $\lambda_j z^{\epsilon_j}$
with $|\lambda_j|=1$, $\epsilon_j=\pm1$. In \eqref{eq:real} only
two powers occur among the three exponents and their sum, whether
the signs agree or are mixed. Those observed columns span at most
two complex dimensions, a contradiction. Thus $\dim V=3$.

No two $Q_i$ agree identically on $V$. Otherwise the associated
block maps differ by an isometry of their images extending to an
orthogonal map of the planes. At contacts two coordinates would be
proportional or conjugate-proportional. In the latter case their
product is constant, making the first row of \eqref{eq:real}
proportional to the remaining row. Either case contradicts the
four independent columns. The three $Q_i$ are also affinely
independent. Otherwise one is a strict convex combination of the
other two. Its kernel is the intersection of their kernels, zero
since the sum is positive definite. A planar block on a three-space
cannot have zero kernel.

Choose projective coordinates on $V$ carrying the four selected
points to $e_1,e_2,e_3,(1,1,1)^t$, possible by noncollinearity.
Quadratics vanishing on these points are spanned by $uv-uw$ and
$uv-vw$ in coordinates $(u,v,w)$. Two independent differences of
the $Q_i$ form a basis of that space. The common projective zeros
are exactly the four selected points. Thus all contacts have been
found. Their projectors are linearly independent by conjugation
with the inverse of the observed column matrix. The face is their
simplex, and any representing probability measure on projectors
is supported on these contacts, with unique weights.
\end{proof}

\section{A maximal subtraction in the phase cone}\label{sec:subtract}

For a PSD matrix $G$ and nonzero $x\in\ran G$, set
\[
 \ell_G(x)=x^*G^+x,\qquad t_G(x)=1/\ell_G(x),
\]
where $G^+$ is the inverse on its range and zero on the kernel.
Whitening on the range shows that $t_G(x)$ is the largest scalar
$t$ with $G-t[x]\succeq0$. At this weight the rank drops by one.
For a positive decomposition $G=\sum_j w_j[x_j]$,
\begin{equation}\label{eq:cost}
 \sum_j w_j\ell_G(x_j)=\tr(G^+G)=\rank G.
\end{equation}
Write $\widehat{\K}$ for the cone of nonnegative multiples of elements
of $\K$. A PSD matrix with constant positive diagonal can be normalized
by dividing by that diagonal. All the product-entry specifications of
Lemma~\ref{lem:five} scale linearly under this operation.

\begin{lemma}\label{lem:leverage}
If $C\succ0$ belongs to $\K$, there is an $x\in\T^4$ such that
$C-t_C(x)[x]\in\widehat{\K}$.
\end{lemma}
\begin{proof}
Fix a phase vector $y$. The interval of $s\ge0$ such that
$C-s[y]\in\widehat{\K}$ is compact and contains zero. Its upper
endpoint is at most $t_C(y)<1$, since at the PSD endpoint the
residual has rank three, and zero diagonal would force rank zero.
If the endpoints agree we are done. Otherwise at the phase endpoint
the normalized remainder is positive definite and on the boundary,
since interior would permit further subtraction.

Represent that remainder by finitely many phase vectors and restore
the removed atom if its weight is positive. This gives simultaneously
\[
 C=\sum_j w_j[x_j],\qquad D=\sum_j w_j[v(x_j)] ,
\]
where $v$ is as in Lemma~\ref{lem:five}. The completion of the
remainder has rank three by Lemma~\ref{lem:boundary}, so $\rank D\le4$.
By \eqref{eq:cost} some common index satisfies
$\ell_D(v(x_j))\le\ell_C(x_j)$. Put $x=x_j$.
We can subtract $t_C(x)[v(x)]$ from $D$ while maintaining positivity.
The result completes the normalized residual after the common scaling.
Lemma~\ref{lem:five} gives the claim.
\end{proof}

The use of a common representing list in \eqref{eq:cost} matters.
An unrelated low-rank completion does not give this comparison.

\section{Pairs of phases in the inverse metric}\label{sec:pairs}

For $C\in\Ell$, $C\succ0$, let $K=C^{-1}$ and put
\[
 \mathcal P_C=\{(x,y)\in\T^4\times\T^4:x^*Ky=0\}.
\]
Neither the next lemma nor the connectedness theorem requires that
$C$ belong to $\K$.

\begin{lemma}[Quadrilateral fibres]\label{lem:quadrilateral}
For $0\le a\le b\le c\le d$ and $d>0$ the phase solutions of
\[
 au+bv+cw+dt=0
\]
exist exactly when $d\le a+b+c$. When nonempty the solution set is
disconnected exactly when $a+d<b+c$. In that case the two real
equations have independent differentials at every solution.
\end{lemma}
\begin{proof}
The resultant lengths of the two pairs fill $[b-a,b+a]$ and
$[d-c,d+c]$. Intersection is equivalent to the asserted polygon
inequality. If $a+d<b+c$, then $a<b$ and the entire shorter
interval lies strictly inside $(d-c,d+c)$. The two longer edges
are never collinear, so their two angles give independent
differentials. The sign of their oriented area separates the
solutions, and conjugation reverses it.

Otherwise the common lengths fill $[d-c,a+b]$. For $a>0$ and
$d>c$, rotate the resultant to a fixed ray. The two triangle
solutions for each pair vary continuously with length, with two
reflection choices. The choices for the longer pair merge at the
left endpoint and those for the shorter pair at the right. These
four branches therefore have connected union, including a singleton
interval where both triangles are flat. Restoring the overall phase
keeps it connected. For $a=0$, the conditions give $d=b+c$ and
the nonzero edges are aligned, with arbitrary phases on zero edges.
For $d=c$ we must have $a=b$. At resultant zero the two pairs
separately cancel, a connected family meeting the closure of every
positive-length branch. This covers all tied and zero cases.
\end{proof}

\begin{theorem}[Connectedness]\label{thm:connected}
The space $\mathcal P_C$ is connected and projects onto both tori.
\end{theorem}
\begin{proof}
Fix $x$ and write $p=Kx$. The PSD matrix
$R=C-t_C(x)[x]$ has rank three and positive constant diagonal.
Its kernel is spanned by $p$. In a Gram representation by equal-norm
vectors the kernel relation implies the polygon inequality on
$|p_i|$. Hence $F_x=\{y\in\T^4:p^*y=0\}$ is nonempty by
Lemma~\ref{lem:quadrilateral}, allowing permutation and phase changes.

\smallskip\noindent
\emph{At least one fibre is connected.}
Otherwise the shortest $|p_h|$ is unique by the strict inequality
of Lemma~\ref{lem:quadrilateral}. Its index is fixed by continuity
on $\T^4$. For every $i\ne h$, row $i$ of $K$ never annihilates
a phase vector. The polygon criterion forces a strictly dominant
entry. It must be the diagonal, because for $j\ne i$,
\[
 |K_{ij}|=\left|\sum_{k\ne j}K_{ik}C_{kj}\right|
       \le\sum_{k\ne j}|K_{ik}|
\]
by $KC=I$ and $|C_{kj}|\le1$. Let
$g_i=K_{ii}-\sum_{j\ne i,h}|K_{ij}|>|K_{ih}|$.
Set $x_i=1$ and take the phases at $j\ne i,h$ so that
$K_{ij}x_j$ is nonpositive real. Vary $x_h=z$. For some fixed
complex $u$ we have for every $z\in\T$
\[
 |u+K_{hh}z|<|g_i+K_{ih}z|.
\]
Aligning $K_{hh}z$ with $u$ gives $|u|+K_{hh}<g_i+|K_{ih}|$.
Minimizing the right side gives
$K_{hh}-|u|<g_i-|K_{ih}|$. Thus $K_{hh}<g_i$ for all $i\ne h$.

Choose any $j\ne h$ and put $y=C_{\bullet j}-C_{hj}C_{\bullet h}$.
Then $y_h=0$, $y_j=1-|C_{hj}|^2>0$ and
$Ky=e_j-C_{hj}e_h$. Choose $i$ maximizing $|y_i|$.
Diagonal dominance and the preceding inequality imply
\[
 1\ge |(Ky)_i|\ge g_i |y_i|>K_{hh}(1-|C_{hj}|^2)\ge1 .
\]
The last inequality follows from the two-coordinate principal
inverse bound, or Cauchy--Schwarz applied to $C^{-1/2}e_h$ and
$C^{1/2}(e_h-C_{jh}e_j)$. This contradiction proves the claim.

\smallskip\noindent
\emph{A separation is impossible.}
If the pair space splits into two nonempty relatively open and
closed parts, their first projections are closed by compactness
and cover the torus. A point lying in only one projection is
interior to it. At a point in both projections the fibre is
disconnected. The last assertion of Lemma~\ref{lem:quadrilateral}
permits solving for two angles of $y$ locally by the real implicit
function theorem near a point of each part. In particular both
projections contain a neighborhood. Thus both projections are open
as well as closed and equal the whole torus, contradicting the
connected fibre just constructed. Symmetry gives surjectivity for
the other projection.
\end{proof}

\section{Vanishing of a signed cubic}\label{sec:length}

\begin{lemma}[Rank two]\label{lem:two}
Let $R\succeq0$ have rank two and constant diagonal. It is a positive
sum of two phase projectors precisely when $\oo(R)=0$.
\end{lemma}
\begin{proof}
Divide by the positive diagonal and write $R_{ij}=v_i^*v_j$ for unit
vectors in $\CC^2$. With $\sigma$ the three Pauli matrices define unit
Bloch vectors $p_i\in\RR^3$ by $[v_i]=(I+p_i\cdot\sigma)/2$.
The trace of the product of three such projectors gives
$T_{ijk}=\det(p_i,p_j,p_k)/4$. Therefore
\[
 4\oo(R)=\det(p_2-p_1,p_3-p_1,p_4-p_1)
\]
in this normalization. Vanishing is equivalent to a unit direction
$n$ with the four $n\cdot p_i$ equal. In the eigenbasis of
$n\cdot\sigma$ each spinor has the same two squared coordinate
moduli $(1\pm n\cdot p_i)/2$. The two Gram summands are then phase
projectors with these weights. Conversely a two-atom representation
gives exactly such a Gram realization and hence zero determinant.
\end{proof}

\begin{lemma}[Cubic cancellation]\label{lem:cubic}
Let $R$ be Hermitian, $R=\sum_j w_j[y_j]$ with $y_j\in\T^4$ and
$w_j>0$. If $s_j>0$ and $\sum_j w_j/s_j=3$, then
\[
 \sum_j \frac{w_j}{s_j}\,\oo(R-s_j[y_j])=0 .
\]
\end{lemma}
\begin{proof}
For each phase vector $y$ the cubic $\oo(R-s[y])$ is affine in $s$.
Indeed conjugate by $\diag(\bar y)$ to make $y$ all ones.
The cubic coefficient is real before taking the imaginary part.
For each triangle the quadratic coefficient is the imaginary part
of the sum of its three directed edge entries. Each edge occurs with
opposite orientations in the alternating sum, cancelling these
coefficients. Thus
$\oo(R-s[y])=\oo(R)-s\,D\oo_R([y])$.
Summing with the indicated weights gives
$3\oo(R)-D\oo_R(R)=0$ by homogeneity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:four}]
First take $C\succ0$ in $\K$. For $(x,y)\in\mathcal P_C$, define
\[
 B(x,y)=C-t_C(x)[x]-t_C(y)[y],\qquad
 b(x,y)=\oo(B(x,y)).
\]
Whitening by $C^{-1/2}$ subtracts orthogonal rank-one projections.
Consequently $B$ is PSD of rank two with constant diagonal.
The function $b$ is continuous. Any zero completes a four-term
representation by Lemma~\ref{lem:two}.

Take $x$ from Lemma~\ref{lem:leverage} and represent
$R=C-t_C(x)[x]=\sum_j w_j[y_j]$ with positive weights.
Each $y_j$ lies in the range of $R$, so $x^*Ky_j=0$.
Whitening as above shows that $t_R(y_j)=t_C(y_j)$.
Equation~\eqref{eq:cost} gives $\sum_j w_j/t_C(y_j)=3$.
By Lemma~\ref{lem:cubic} the values $b(x,y_j)$ have a positive
weighted sum equal to zero. Hence the continuous image of the
\emph{whole} connected pair space contains zero by
Theorem~\ref{thm:connected}. Using just the fibre at the selected
$x$ would be unjustified.

Every singular member is a limit of positive definite members by
mixing with $I$. The four-atom parameter space, allowing zero weights,
is compact. This proves the upper bound. Matrix rank gives the
positive definite lower bound, and Example~\ref{ex:flat} below gives
rank-three sharpness.
\end{proof}

The proof yields a second test specific to rank three.
It also identifies the parameter that controls the least length.

\begin{corollary}\label{cor:rankthree}
Suppose $R\in\Ell$ has rank three. For $y\in\ran R\cap\T^4$ let
$\phi(y)=\oo(R-t_R(y)[y])$. Then
\[
 R\in\K\quad\Longleftrightarrow\quad
 \min\phi\le0\le\max\phi .
\]
The toroidal rank is three exactly when $\phi$ has a zero. In
particular, if the sorted kernel moduli $a\le b\le c\le d$ satisfy
$a+d\ge b+c$, every toroidal such $R$ has length three.
\end{corollary}
\begin{proof}
The domain is compact and nonempty by the Gram polygon argument.
Necessity follows from \eqref{eq:cost} and Lemma~\ref{lem:cubic}.
For sufficiency choose a phase vector $x$ outside $\ran R$,
possible since the torus spans. For $0<\epsilon<1$ set
$C=(1-\epsilon)R+\epsilon[x]$. Then $C\succ0$,
$t_C(x)=\epsilon$ by the rank drop, and each $y$ in the displayed
domain is a mate of $x$. Whence $b(x,y)=(1-\epsilon)^3\phi(y)$.
By connectedness there exists a zero somewhere on $\mathcal P_C$,
and hence a four-atom representation of $C$. Let $\epsilon\to0$.
If $\phi$ vanishes, Lemma~\ref{lem:two} gives three atoms for $R$.
Conversely, in a representation by exactly three atoms the columns
must be independent. Deleting any one lowers the rank to two,
so its assigned weight is maximal and the residual uses two atoms. The final statement follows from
Lemma~\ref{lem:quadrilateral}.
\end{proof}

\section{Two rank obstructions}\label{sec:examples}

\subsection{Rank in the lift}
There are sixteen independent real constraints in \eqref{eq:paired}
at $q=3$. Six fix the diagonal, three complex equations identify the
within-block off-diagonals, and two complex equations identify the
cross-diagonal entries. The count eleven used in the argument of
\cite[Appendix~A.1]{SSA} is consistent with counting each complex
equation once. The real dimension bound on the rank of an extreme
point is four. The following example attains it. This concerns a
step in the proof of the rank reduction, without contradicting the
projected equivalence of \cite[Lemma~11]{SSA}.

\begin{example}\label{ex:extreme}
Let $H$ have the six rows
\[
 2e_1^t,\quad 2e_2^t,\quad a=(1,1,-i,-1),\quad
 2e_3^t,\quad 2e_4^t,\quad b=(-i,1,1,1).
\]
Then $T=HH^*/4$ belongs to $\F_3$ and both $T$ and $\pi T$ have rank
four. If $T$ were the midpoint of two feasible matrices, positivity
would force their difference to be $HXH^*$ with $X$ Hermitian and
satisfying the homogeneous equations. The coordinate rows give
zero diagonal in $X$. Set $X_{12}=X_{34}=x$, $X_{13}=X_{24}=y$,
$X_{14}=z$, $X_{23}=w$, using the block equalities. The remaining
within-block comparisons give
\[
 i(y-\bar y)-z-\bar w=0,\qquad i(w-\bar z)-y-\bar y=0 .
\]
Thus $z=w=-i\bar y$. Comparing the last cross diagonal with the first
gives $0=aXb^*-4y=(1-i)(x-\bar x)-2i\bar y$, so
$y=(1+i)\Im x$ and $z=w=-y$. The equations $aXa^*=bXb^*=0$
reduce to $\Re((1+i)x)=\Re((1-i)x)=0$. Hence $X=0$. This proves
extremality. The same injectivity precludes any distinct feasible
matrix supported on $\ran T$, in particular a paired projector.
Yet $\pi T$ is the uniform mixture of
\[
 \left[\left(1,p,(1+p+q-pq)/2,iq\right)^t\right],\qquad
                   p,q\in\{-1,1\},
\]
by orthogonality of $1,p,q,pq$. Their paired completions give a
different lift.
\end{example}

\subsection{Flatness and length}
Sinjorgo \cite[Sec.~1.5, p.~16]{Thesis} explicitly identified errors
in the proofs of Theorem~4 and Lemma~11 of \cite{SSA} and replaced
them with weaker results in Lemma~3.33, Theorem~3.34 and Lemma~3.35.
The unrestricted rank-length identity in \cite[Theorem~4]{SSA}
fails by \cite[Example~16]{GL}. A PSD subtraction at the maximal
weight can leave the phase cone.
The following example also tests the stronger flat-extension
description in \cite[Remark~6]{SSA} and \cite[Remark~3.37]{Thesis}.

\begin{example}\label{ex:flat}
In the original order of \eqref{eq:basis} let $X$ be the uniform
mixture of
\[
 [(1,ip,(3+4ip)/5,q)^t],\qquad p,q\in\{-1,1\}.
\]
It has rank three by the orthogonality of the first, second and
fourth coordinates. In any representing ensemble set the first
phase to one. The range relation forces $y=(3+4x)/5$ on every
atom, so $|y|=1$ forces $x=\pm i$. Each sign has weight one half.
Orthogonality of $z$ to $1,x$ gives zero conditional mean of $z$
on each sign, requiring at least two atoms per sign.

In any six-row Gram realization use the labels to denote the Gram
vectors, with inner product linear in the first argument.
The vectors $1,x,z$ are orthonormal and $y=(3+4x)/5$.
Repeated differences give
$\langle1,y/x\rangle=4/5$ and
$\langle y,y/x\rangle=\langle x,1\rangle=0$. Thus
$\langle x,y/x\rangle=-3/5$, and saturation of the norm gives
$y/x=(4-3x)/5$. The vector $z/x$ is orthogonal to $1,y/x,z$
by the same identities and therefore also to $x$. This determines
the lift uniquely and forces rank four.

Translating the six exponents by the exponent of $x$ gives
$(x,x^2,xy,xz,y,z)$, preserving all differences. Any moment
extension on all monomials of total degree at most $k\ge2$ in
the three free phases contains this block. None is flat over $X$.
The four-atom representation gives extensions of rank four in every
such degree. In particular exactness of the projection in
Theorem~\ref{thm:lift} holds alongside failure of this rank-preserving
extension property.
\end{example}

\section*{Verification and scope}
The accompanying Lean 4.33.1 project verifies the projection,
the sum of squares formula for real linear objectives, both rank
examples, the membership inequality, the four-atom bound and
Corollary~\ref{cor:rankthree}. An affine constant cancels on subtracting
the minimum. The alternating cubic in Lean has the opposite overall
sign, which preserves zeros, weak sign straddling and squares.
The classification of proper exposed faces meeting the positive
definite cone and the associated uniqueness assertion have written
proofs only. The arguments are independent of numerical optimization.

OpenAI Codex contributed extensively to the mathematics, formalization,
checking and writing. The manuscript is primarily AI-generated and
has not undergone human review.

\end{document}